\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\mathbf 1}

\usepackage{esint,bm,mathrsfs}
\DeclareMathOperator{\supp}{supp}

\title[Cantor Contact and Maximal Functions of BV Data]{Cantor Contact and Maximal Functions of BV Data}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\hypersetup{pdftitle={Cantor Contact and Maximal Functions of BV Data},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}

\begin{document}
\begin{abstract}
We answer Lahti's question affirmatively. For every real $u\in BV(\R^d)$ and every positive aperture, the ball maximal function strictly exceeds the approximate upper limit of $|u|$ at $|D^c u|$-almost every point. For $d\ge2$ the maximal function belongs to $W^{1,1}_{\rm loc}$ with integrable gradient for every such input exactly when the aperture is at least one.
\end{abstract}
\maketitle

\section{Introduction}
Put $g=|u|$ and
\[
 A_sg(x)=\sup_{|z-x|\le\alpha s}\fint_{B(z,s)}g,\qquad
 U(x)=M_\alpha u(x)=\sup_{s>0}A_sg(x).
\]
The operator $M_0$ is the centered Hardy--Littlewood maximal operator. At $\alpha=1$ this is the uncentered ball maximal operator, since centers on the boundary can be approximated from the interior. Lahti \cite[p.~15]{Lahti} asked whether its contact set with $g^\vee$, the approximate upper limit, is null for the Cantor part of the variation. His Proposition 8.1 settles dimension one. We use the standard decomposition $Dg=D^ag+D^jg+D^cg$ and the approximate representative $\widetilde{g}$ as in \cite{AFP}.

\begin{theorem}\label{detach}
For $d\ge1$ and $\alpha>0$, there is $c=c(d,\alpha)>0$ such that with $\mu=|Dg|$, at $(|D^ag|+|D^cg|)$-almost every point,
\[
 \limsup_{s=2^{-k},\,k\to\infty}
 \frac{A_sg(x)-\widetilde{g}(x)}{s^{1-d}\mu(B(x,4s))}\ge c .
\]
In particular $U>g^\vee$ at $|D^cu|$-almost every point.
\end{theorem}
\begin{theorem}\label{jump}
For $d\ge2$ and $\alpha>0$,
\[
 D^sU=\nu_g(g^\vee-U)_+\,\mathcal H^{d-1}\!\restriction J_g,
\]
where $\nu_g$ points toward the higher trace. The estimate
$U\in W^{1,1}_{\rm loc}$, $\|\nabla U\|_1\le C_{d,\alpha}|Du|(\R^d)$
holds for every $u\in BV(\R^d)$ if and only if $\alpha\ge1$.
\end{theorem}
The first result uses only the input variation. The second uses the following input from \cite[Theorem 1.1]{PTZ}. If $d\ge2$, $0<a\le A<\infty$ and $u\in BV(\R^d)$, then $M_\alpha u\in L^1_{\rm loc}$ and
\[
 |D M_\alpha u|(\R^d)\le C(d,a,A)|Du|(\R^d)\qquad (a\le\alpha\le A).
\]
In particular the input supplies finite variation even in the range where jumps survive. We give the trace argument for the supremum explicitly, in connection with the single-kernel formula of Long \cite[Theorem 9.1]{Long}.

\section{Truncation on a contact set}
\subsection*{Locality of the diffuse derivative}
Write $D^d v=D^a v+D^c v$ in this proof. Suppose $v\in BV_{\rm loc}$ and $A$ is a Borel set of approximate continuity points with $\widetilde v=c$ throughout $A$. For $t<c$, the densities of $\{v>t\}$ at points of $A$ are one. For $t>c$ they are zero. For almost every $t$ the superlevel set has locally finite perimeter, and its reduced boundary consists of points of density $1/2$. Thus, on every relatively compact open set $O$, coarea gives
\[
 |Dv|(A\cap O)=\int_{\R}P(\{v>t\},A\cap O)\,dt=0.
\]
The single level $t=c$ does not affect the integral. Exhaustion removes $O$. If $v,w$ have the same approximate value on $A$, apply the argument to $v-w$ with $c=0$. Uniqueness of the absolutely continuous and singular parts then gives equality of their Cantor derivatives on $A$ as well.

Apply this to $g=|u|$. At approximate continuity points of $u$, the approximate value of $g$ is $|\widetilde u|$ by the Lipschitz property of absolute value. On the positive and negative sets locality gives respectively $D^c g=D^c u$ and $D^c g=-D^c u$. On the zero set both derivatives vanish. The exceptional set of approximate discontinuities is $\mathcal H^{d-1}$-sigma-finite by the $BV$ structure theorem \cite{AFP}, so it is null for both Cantor measures. In particular
\[
 |D^c g|=|D^c u| .
\]
At $|D^c g|$-almost every point the denominators in Theorem~\ref{detach} are positive at all scales, since the complement of $\supp\mu$ is $\mu$-null. A positive limsup supplies a radius at which $A_sg>\widetilde g=g^\vee$. This proves the stated consequence once the quantitative estimate is established.

\subsection*{Truncation under convergence}

Let $h_j\in BV(D)$ converge to $h$ in $L^1$ on an open ball $D$. Suppose $G_j\subset D$ is a Borel set of approximate continuity points of $h_j$ with $|Dh_j|(D\setminus G_j)\to0$ and $\widetilde{h}_j\ge l$ on $G_j$ for all sufficiently large $j$. Then $v_j=\min(h_j,l)$ has approximate value $l$ on $G_j$. For $t<l$ the set $\{v_j>t\}$ has density one there, and for $t>l$ it has density zero. Its reduced boundary therefore misses $G_j$ at almost every level. Coarea gives
\[
 |Dv_j|(G_j)=\int_{\R}\mathcal H^{d-1}(G_j\cap\partial^*\{v_j>t\})\,dt=0,
 \qquad |Dv_j|(D\setminus G_j)\le |Dh_j|(D\setminus G_j).
\]
Truncation is $1$-Lipschitz, so $v_j\to\min(h,l)$ in $L^1(D)$. Lower semicontinuity forces this limit to be constant almost everywhere on $D$. This observation permits passage to the limit without pointwise convergence at variation-typical points.

\section{Blow-up and a shifted ball}
\begin{proof}[Proof of Theorem~\ref{detach}]
It is enough to work with $\min(\alpha,1)$, since enlarging the set of centers increases each $A_sg$. Suppose there is no positive uniform lower bound. For each $j$ choose an input $g_j$ for which the limsup is less than $1/j$ on a set of positive diffuse variation. Restrict to approximate continuity points in $\supp\mu_j$, where $\mu_j=|Dg_j|$. For an integer $m$ impose the countably many inequalities
\[
 A_sg_j(y)\le\widetilde g_j(y)+j^{-1}s^{1-d}\mu_j(B(y,4s)),
 \qquad s=2^{-k},\ k\ge m.
\]
These are Borel conditions up to the choice of the approximate representative. Indeed $A_sg_j$ is continuous by uniform continuity of translations in $L^1$, while open-ball mass is lower semicontinuous. The union over $m$ contains the failure set. Thus some common starting index $m_j'$ works on a Borel subset $E_j$ of positive $\mu_j$-mass.

At $\mu_j$-almost every $x$ arbitrarily small dyadic $r$ satisfy
$\mu_j(B(x,r/2))\ge2^{-d-1}\mu_j(B(x,r))$.
Indeed, failure below a dyadic radius $r_0$ would imply
\[
 \mu_j(B(x,2^{-m}r_0))\le2^{-m(d+1)}\mu_j(B(x,r_0)).
\]
Group these points by a common $r_0$, a bound on the initial mass and a bounded region. A maximal $r$-separated subset has $O(r^{-d})$ points, so its covering balls at $r=2^{-m}r_0$ have total mass $O(r)$. Let $m\to\infty$ and take the countable union.

Take a density point $x_j$ of $E_j$ where the polar vector of $Dg_j$ differentiates, with value $e_j$. Choose such a radius $r_j$ below the starting scale so that the relative mass of the complement and the average polar error are each below $1/j$. On $B=B(0,1)$ put
\[
 h_j(y)=\frac{g_j(x_j+r_jy)-(g_j)_{B(x_j,r_j)}}
 {r_j^{1-d}\mu_j(B(x_j,r_j))},\quad
 G_j=(E_j-x_j)/r_j,\quad \lambda_j=|Dh_j|.
\]
To see the normalization, let $T_j(y)=x_j+r_jy$ and $m_j=\mu_j(B(x_j,r_j))$. For $\varphi\in C_c^1(B;\R^d)$ change variables in the distributional derivative. The mean term integrates to zero and the derivative of $\varphi\circ T_j^{-1}$ contributes $r_j^{-1}$, so
\[
 -\int_B h_j\operatorname{div}\varphi\,dy
 =\frac1{m_j}\int_{T_j(B)}\varphi(T_j^{-1}z)\cdot dDg_j(z).
\]
As $T_j$ is bijective, taking total variation gives $\lambda_j(A)=\mu_j(T_j(A))/m_j$ on every Borel $A\subset B$. In particular $\lambda_j(B)=1$, $\lambda_j(B/2)\ge2^{-d-1}$,
$\lambda_j(B\setminus G_j)<1/j$ and $\|Dh_j-e_j\lambda_j\|_{\rm TV}<1/j$.
Poincar\'e and compactness yield along a subsequence $h_j\to h$ in $L^1(B)$, $e_j\to e$ and $\lambda_j\rightharpoonup^*\lambda$ locally. Testing with a cutoff equal to one on $B/2$ shows $Dh=e\lambda\ne0$. For any $\xi\perp e$ we have $\partial_\xi h=0$ in distributions, whereas $\partial_e h=\lambda\ge0$. Convolution with a nonnegative mollifier preserves both properties on smaller concentric balls. Each smooth approximation is constant on the connected slices perpendicular to $e$ and increasing in the $e$ direction. On a compact subinterval of the axial coordinate, the slice areas in a sufficiently large inner ball are bounded below. Thus $L^1$ convergence on that ball implies local $L^1$ convergence of the one-dimensional profiles there. Their distributional derivatives remain nonnegative in the limit. Exhausting $B$ gives $h(y)=F(e\cdot y)$ almost everywhere for a nonconstant nondecreasing $F$.

Take the left-continuous representative. It has a smooth lower support $\psi$ of positive derivative at some interior $t_0$. The compact-set inequality under local weak convergence gives $\lambda(\overline{B/2})\ge2^{-d-1}$, so $F$ is nonconstant on $(-3/4,3/4)$. Choose $-3/4<a<t_1<b<3/4$ with $F(t_1)<F(b)$ and minimize $F(t)+\epsilon/(t-a)$ on $(a,b]$. Lower semicontinuity and small $\epsilon>0$ give an interior minimizer. Subtract $\epsilon/(t-a)$ from the minimum to obtain $\psi$.

Put $y_0=t_0e$. Write $Q_s=B(y_0+s\alpha e/2,s)$. For small $s$, $e\cdot Q_s$ lies inside $(a,b)$. Since $\psi$ touches from below and the mean of $e\cdot z$ over the unit ball vanishes,
\[
\begin{aligned}
 \fint_{Q_s}h
 &\ge \fint_{B(0,1)}\psi(t_0+s(\alpha/2+e\cdot z))\,dz\\
 &\ge F(t_0)+\tfrac12 s\alpha\psi'(t_0)-C_\psi s^2.
\end{aligned}
\]
Fix a dyadic $s$ so small that the error is at most $s\alpha\psi'(t_0)/4$ and the containment below holds. The ball is now fixed, and $\left|\fint_{Q_s}(h_j-h)\right|\le |Q_s|^{-1}\|h_j-h\|_{L^1(B)}\to0$. The same ball is admissible at every $y\in D=B(y_0,s\alpha/2)$, since its center is within $\alpha s$ of $y$. We choose $s$ so that $|y|+4s\le |t_0|+(\alpha/2+4)s<1$, hence $B(y,4s)\subset B$. For $y\in G_j\cap D$ the original center $T_j(y_0+s\alpha e/2)$ is admissible at $T_jy$ and $r_js$ is dyadic below the starting scale. Subtracting the common mean and dividing by $r_j^{1-d}m_j$ gives
\[
 \fint_{Q_s} h_j
 \le \widetilde h_j(y)+\frac{s^{1-d}}{j}
 \frac{\mu_j(T_jB(y,4s))}{m_j}
 \le \widetilde h_j(y)+\frac{s^{1-d}}j.
\]
Set $\gamma=\fint_{Q_s}h-F(t_0)>0$ and $l=F(t_0)+\gamma/2$. For large $j$ the average error and $s^{1-d}/j$ are each less than $\gamma/4$. Hence $\widetilde h_j\ge l$ on $G_j\cap D$. The truncation argument applies because $\lambda_j(D\setminus G_j)\le1/j$. It forces $\min(h,l)$ to be constant almost everywhere on $D$.

Both half-balls cut from $D$ by $e\cdot y=t_0$ have positive measure. On the left $F(e\cdot y)\le F(t_0)$ by monotonicity. On a right-hand slab of positive measure, $\psi(e\cdot y)>\psi(t_0)$ because $\psi'(t_0)>0$. There both $F(e\cdot y)$ and $l$ exceed $F(t_0)$.

This contradiction proves the theorem.
\end{proof}

\section{Traces and the aperture threshold}
\begin{proof}[Proof of Theorem~\ref{jump}]
By \cite{PTZ}, $U$ is locally integrable and $|DU|(\R^d)\le C_{d,\alpha}|Du|(\R^d)$. At $\mathcal H^{d-1}$-almost every $x$ the input admits the model
\[
 P(y)=a+(b-a)\ind_{\{(y-x)\cdot e>0\}},\quad
 \int_{B(x,r)}|g-P|=o(r^d),
\]
where $a=g^\wedge(x)$, $b=g^\vee(x)$ and $e=\nu_g$ at jumps. Elsewhere $a=b$. For any $|z-x|\le\alpha s$,
\[
 \left|\fint_{B(z,s)}g-\fint_{B(z,s)}P\right|
 \le\frac{1}{|B(0,1)|s^d}\int_{B(x,(1+\alpha)s)}|g-P|=o(1).
\]
The estimate is uniform in $z$. The average of $P$ is maximal when $(z-x)\cdot e=\alpha s$, since each increase of this coordinate enlarges the portion of the translated unit ball above the interface. Taking $z=x+\alpha se$ gives the limiting average $a+(b-a)p_\alpha$. This bounds the small-radius supremum, and for $s\ge s_0>0$ the bound $\|g\|_1/(|B(0,1)|s_0^d)$ suffices. Hence $a+(b-a)p_\alpha\le U(x)<\infty$, where
$p_\alpha=|B(0,1)\cap\{z:z\cdot e>-\alpha\}|/|B(0,1)|$.
Lower semicontinuity and $U\ge g$ almost everywhere give lower trace bounds $U(x)$ and $\max(U(x),b)$ on the low and high sides.

For the reverse bounds take $y\in B(x,r)$ and fix $t>r$. The supremum $H_t$ over radii at least $t$ is Lipschitz with constant $C_dt^{-d}|Dg|(\R^d)$ by the $BV$ translation inequality. For $r\le s<t$ the error of replacing $g$ by $P$ is bounded by
$C_d\sup_{0<s<t}s^{-d}\int_{B(x,(2+\alpha)s)}|g-P|=o_{t\to0}(1)$.
For $s<r$ it is dominated by $C_{d,\alpha}M_0(\ind_{B(x,(2+\alpha)r)}|g-P|)(y)$. Writing $v_r=\ind_{B(x,(2+\alpha)r)}|g-P|$, weak type $(1,1)$ gives, for every fixed $\eta>0$,
\[
 |\{y\in B(x,r): C_{d,\alpha} M_0v_r(y)>\eta\}|
 \le C'_{d,\alpha}\eta^{-1}\int_{B(x,(2+\alpha)r)}|g-P|=o(r^d).
\] On the low side the step averages are at most $a+(b-a)p_\alpha$ by translation to the separating plane, and on the high side at most $b$. More explicitly let $L_-=U(x)$ and $L_+=\max(U(x),b)$. Given $\eta>0$, first choose $t$ so that the intermediate error is less than $\eta$. For this fixed $t$ choose $r<t$ small enough that $C_dt^{-d}|Dg|(\R^d)r<\eta$. Then $H_t(y)\le H_t(x)+\eta\le U(x)+\eta$. Outside the exceptional set just estimated, all three ranges of radii therefore give $U(y)\le L_\pm+\eta$ on the respective sides. Lower semicontinuity gives $U(y)\ge U(x)-\eta$ near $x$, and on the upper side the set where $g<b-\eta$ has volume $o(r^d)$ by the input model. These two density statements identify the approximate traces. Their difference is
\[
 L_+-L_-=\max(U(x),b)-U(x)=(g^\vee(x)-U(x))_+ .
\]
When $a=b$ it vanishes. Otherwise the normal toward the larger trace is $e$ whenever the difference is positive. The jump formula for $BV$ functions now gives the claimed expression for $D^jU$.

The jump set $J_g$ is countably rectifiable and $\mathcal H^{d-1}$-$\sigma$-finite, so $|D^cU|(J_g)=0$. Away from $J_g$ the approximate value of $U$ equals its pointwise value. On $\{U=\widetilde{g}\}$ locality gives $D^cU=D^cg$, which vanishes there by Theorem~\ref{detach}. At strict inequality the small averages converge uniformly in the allowed centers to $\widetilde{g}(x)$, so $U=H_{1/m}$ for some integer $m$. Locality on this countable union eliminates the remaining Cantor part.

For $\alpha\ge1$, $p_\alpha=1$ eliminates jumps. Conversely take the indicator of a half-ball. On the relative interior of its flat face all averages are bounded by $p_\alpha$ and small balls realize that value. Thus the jump height is $1-p_\alpha>0$ for $\alpha<1$.
\end{proof}

\Needspace{12\baselineskip}
\section*{Lean formalization}
Lean 4 source files associated with this paper are available in the
\href{https://github.com/alizeisnotalice/PTZ-Lean/tree/main/Papers/cantor-contact-and-maximal-functions-of-bv-data}{PTZ Lean repository}. The files include auxiliary results and results stated under explicit hypotheses. Their coverage of the theorems in this paper has not been independently verified, and a complete formal verification of the paper is not claimed.

\section*{Declaration of AI use}
The authors used OpenAI Codex for mathematical reasoning, proof development, literature searches, drafting, revision and \LaTeX{} typesetting. In particular, Codex assisted with the rescaling of the variation measure and the shifted-ball comparison. The authors take full responsibility for the content of this paper.


\begin{thebibliography}{99}
\bibitem{AFP} L. Ambrosio, N. Fusco and D. Pallara, \emph{Functions of bounded variation and free discontinuity problems}, Oxford, 2000.
\bibitem{Lahti} P. Lahti, \href{https://arxiv.org/abs/2007.05752}{\emph{On the regularity of the maximal function of a BV function}}, J. Differential Equations \textbf{300} (2021), 53--79.
\bibitem{Long} Z. Long, \href{https://arxiv.org/abs/2610.35760v1}{\emph{Endpoint gradient bounds for centered convex maximal operators and probability kernels}}, arXiv:2610.35760v1 (2026).
\bibitem{PTZ} Y. Peng, H. Tang and Z. Zheng, \href{https://hexagonmath.org/2612.07139v1}{\emph{Endpoint Sobolev regularity of the uncentered Hardy--Littlewood maximal operator}}, Hexagon 2612.07139v1 (2026).
\end{thebibliography}
\end{document}